\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,graphicx}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={How many copies are needed for a rational Lambert sum?},
 pdfsubject={Unique infinite expansions and the least multiplicity at large integer bases}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\thm}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\lem}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}

\newcommand{\pr}{P^-}
\newcommand{\ind}{\mathbf 1}

\newcommand{\lcm}{\operatorname{lcm}}

\begin{document}
\begin{center}
{\fontsize{16.6}{20}\selectfont\bfseries How many copies are needed for a rational Lambert sum?\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Erd\H{o}s Problem~257 asks whether every infinite subsum of
\(\sum_{n\ge1}1/(2^n-1)\) is irrational. We previously proved
that the answer is yes when 2 is replaced by any sufficiently
large integer \(b\), even if each term may be used up to
\(\lfloor\delta b\rfloor\) times for an absolute \(\delta>0\).

With \(b\) copies, every number in an interval is representable.
We asked whether all \(b\) are needed to make even one rational sum
using infinitely many terms. We prove that for all sufficiently
large \(b\), \(b-1\) copies suffice and at least \(b-C\) are
necessary, for an absolute constant \(C\).

With \(b-1\) copies, each term outweighs all available copies of
later terms combined. Yet for every \(m\ge1\) we obtain every
positive multiple of \(1/b^{2m+1}\) up to \(1/b^m\), uniquely.
Dividing the spacing by \(b\) leaves exactly \(b-1\) missing values.
For \(1/b^m\) we give a common rule for the multiplicities across
bases. It holds for more positions than any fixed power of \(b\)
as \(b\to\infty\), uniformly in \(m\). The binary problem remains open.
\end{abstract}

\section{What if we allow repetitions?}\label{intro}

Choose infinitely many distinct terms from
\[
          \frac1{b-1},\qquad\frac1{b^2-1},\qquad
          \frac1{b^3-1},\qquad\ldots
\]
Must their sum be irrational? For \(b=2\) this is
\href{https://www.erdosproblems.com/257}{Erd\H{o}s Problem~257}
\cite[p.~105]{E88}. Erd\H{o}s also considered arbitrary integer
bases \(b\ge2\) \cite[p.~222, (2)]{E68}.
In \cite[Theorem~1]{Large} we proved that for sufficiently large
\(b\) the answer is yes, even with up to \(\lfloor\delta b\rfloor\)
copies per term for an absolute \(\delta>0\).

With \(b\) copies we can make every number in an interval.
We ended that paper by asking whether all \(b\) are needed to
make a rational sum using infinitely many terms \cite[\S8]{Large}.
Here we prove that \(b-1\) suffice for all sufficiently large \(b\).

Try to make \(1/b\) with this allowance. The first term is too large.
Taking \(b-1\) copies of the second leaves \(1/b-1/(b+1)=1/(b(b+1))\).
Take \(b-1\) copies of the third and the remainder falls to
\[
        \frac1{b(b+1)}-\frac1{b^2+b+1}
                =\frac1{b(b+1)(b^2+b+1)} .
\]
The fourth term is now too large.

Why take as many copies as we can afford? Write \(w_n=1/(b^n-1)\).
Since \(b^{-j}<w_j\) and \(w_{n+j}<b^{-j}w_n\), we have
\begin{equation}\label{gap}
              b^{-n}<L_n:=(b-1)\sum_{j>n}w_j<w_n .
\end{equation}
Forgoing one affordable copy leaves at least \(w_n\) to be made
from terms worth at most \(L_n\). So the greedy choice is forced.
If it leaves more than \(L_n\), the target is impossible. We prove
that the procedure succeeds for a whole grid of rational targets.

\begin{theorem}\label{exists}
For every sufficiently large integer \(b\) and every integer \(m\ge1\),
each of the numbers
\[
        \frac{1}{b^{2m+1}},\quad\frac{2}{b^{2m+1}},\quad\ldots,\quad
        \frac{b^{m+1}}{b^{2m+1}}=\frac{1}{b^m}
\]
has a unique representation as an infinite sum of the \(w_n\)
using at most \(b-1\) copies of each. Among the positive multiples
of \(1/b^{2m+2}\) in the same interval \((0,1/b^m]\), the only
missing values are
\[
        k\left(\frac1{b^{m+1}}+\frac1{b^{2m+2}}\right),
                       \qquad 1\le k\le b-1 .
\]
\end{theorem}

\subsection{Could another rational be cheaper?}\label{threshold}

For \(m=1\), \thm{exists} gives all \(b^2\) targets from \(1/b^3\)
to \(1/b\) in steps of \(1/b^3\). The cutoff on \(b\) works for
all \(m\). At \(1/b^m\) we must skip the first \(m\) terms and
take \(b-1\) copies of the next. Could we use fewer copies by
choosing a different rational?

Let \(m(b)\) be the least integer \(M\) for which some integers
\(0\le a_n\le M\), infinitely many nonzero, give a rational value of
\begin{equation}\label{sum}
                   S=\sum_{n\ge1}\frac{a_n}{b^n-1}.
\end{equation}
We call \(a_n\) the multiplicity or digit at position \(n\).
With \(b\) copies the tail \(b\sum_{j>n}w_j\) exceeds
\(b^{1-n}/(b-1)\ge w_n\). Thus the intervals from \(iw_n\) to
\(iw_n+b\sum_{j>n}w_j\), \(0\le i\le b\), overlap.
Keeping the remainder within the available tail gives every
target in \([0,b\sum_{n\ge1}w_n]\), including \(1/b\), which
requires infinitely many terms. This is the interval argument of
Kakeya \cite[p.~251]{Kakeya}.

Our earlier bounds \(b/B\le m(b)\le b\), with \(B\) absolute
\cite[\S8]{Large}, determined the order of growth. We now locate
\(m(b)\) to within an additive constant.

\begin{theorem}\label{cost}
There is an absolute constant \(C\) such that for every sufficiently
large integer \(b\),
\[
                         b-C\le m(b)\le b-1 .
\]
More precisely, let \(S\) in \eqref{sum} be rational, with integer
digits \(0\le a_n\le b\), infinitely many nonzero. For each positive
integer \(D\) there is a reduced residue class such that for every
sufficiently large prime \(h\) in that class, each of the conditions
\[
              b-C\le a_{hp^2}\le b-1,\qquad
              1\le a_{hp^2}\le C
\]
holds for at least \(X\exp(-C'(\log\log X)^2)\) primes
\(X<p<2X\) with \(p\equiv1\pmod D\), for all sufficiently
large \(X\). Here \(C'\) is absolute. The class can depend on the
expansion and \(D\), and the threshold for \(X\) can also depend on \(h\).
\end{theorem}

Thus the same \(h\) gives both small and nearly maximal digits.
We give no useful numerical cutoff for \(b\). Whether \(b-2\) copies
can suffice at arbitrarily large bases remains open.

\subsection{The binary question and earlier methods}\label{background}

At \(b=2\) the allowance \(b-1\) is exactly one. The original
question is therefore whether \(m(2)=2\). Extending the upper bound
\(m(b)\le b-1\) to base two would disprove the conjecture.

A first failure of the greedy procedure gives an unusually precise
approximation. In \cite[\S2]{Fixed} we read that approximation
at several binary places. Hong \cite[Lemma~1, Theorem~4 and \S6]{Hong}
isolated an interval in which a single good place rules out a proposed
failure. He also explained how Lau's bound on the number of prime factors
at successive integers \cite[Proposition~5.1]{Lau} gives a bounded
weighted divisor count there. For binary expansions the size of the
bound matters. Hong's negative answer to Problem~257
\cite[Corollary~16]{Hong} assumes a uniform Hardy--Littlewood
conjecture. Our argument at large bases is unconditional.

The key to \thm{exists} is to choose the place immediately before
a prime. No earlier term contributes at that prime. This buys a factor
\(1/b\), enough to absorb an absolute constant. For \thm{cost} we
need the opposite effect. We force many contributions just after
one of four related places and subtract the four readings so as to
isolate a single multiplicity.

For the target \(1/b\), the first ten digits at all sufficiently large bases are
\begin{center}
\begin{tabular}{c|cccccccccc}
\(n\)&1&2&3&4&5&6&7&8&9&10\\ \hline
\(a_n\)&0&\(b-1\)&\(b-1\)&0&\(b-2\)&1&\(b-2\)&\(b-1\)&\(b-1\)&2
\end{tabular}
\end{center}
\noindent
\thm{rule} explains why the same formulae work across bases on
prefixes longer than any fixed power of \(b\), and why they must
eventually fail at each fixed base.

\section{Reading just before a prime}\label{existsec}

Write \(\tau(n)\) for the number of positive divisors of \(n\).
Throughout, \(\log\) is natural unless the base is indicated.
The following estimate is the only input about primes needed for
\thm{exists}. We prove it in \sect{sieveapp}, together with the
estimate needed for \thm{cost}.

\begin{lemma}\label{prime}
There is an absolute \(K\) such that for every integer \(n\ge2\)
some prime \(n<p<2n\) satisfies
\begin{equation}\label{light}
                    \sum_{j\ge1}2^{-j}\tau(p+j)\le K .
\end{equation}
Given a fixed integer \(D\ge1\), for all sufficiently large \(n\)
we may additionally require \(p\equiv1\pmod D\) and \(p>n+\sqrt n\),
with the same \(K\).
\end{lemma}

\subsection{What a first failure would imply}

Suppose \(0<x\le1/b\). The first term is skipped and \(x\le L_1\).
If the procedure first fails at \(n\ge2\), write
\(r=x-\sum_{d\le n}a_dw_d\) for the remainder just after the choice.
The previous remainder was at most \((b-1)w_n+L_n\).
Thus the last choice used fewer than \(b-1\) copies, since using
all of them could not leave more than \(L_n\). One further copy was
unaffordable. By \eqref{gap},
\begin{equation}\label{failure}
                    b^{-n}<L_n<r<w_n .
\end{equation}
The two outer endpoints differ by just \(b^{-2n}/(1-b^{-n})\).

To use this precision, expand \(w_d=b^{-d}+b^{-2d}+\cdots\).
A copy taken at \(d\) reappears at each multiple of \(d\).
Multiply by \(b^y\) for \(n\le y\le2n-2\). All contributions through
place \(y\), including \(b^{-n}\) from the remainder, become integers.
Consequently
\begin{equation}\label{read}
 b^y x\equiv b^y(r-b^{-n})+
   \sum_{d=2}^n a_d\sum_{\substack{k\ge2\\ kd>y}}b^{y-kd}
                       \pmod 1 .
\end{equation}

\begin{center}
\includegraphics[width=.955\linewidth]{diagram.pdf}
\end{center}
\noindent
For example, if \(n=8\), a dot shows where one copy from a given
row would reappear. Cut after place 12. The column at 13 is empty,
so the first possible contribution to the double sum has weight
\(b^{-2}\). At 14, only rows 2 and 7 can contribute.

Take \(p\) from \lem{prime} and put \(y=p-1\). Since no
\(2\le d\le n\) divides \(p\), the column at \(p\) is always empty. The first term on the right of \eqref{read}
lies in \((0,1/(b^2-1))\) by \eqref{failure}. The double sum is at most
\begin{equation}\label{gain}
 (b-1)\sum_{j\ge1} b^{-1-j}\tau(p+j)
         \le \frac{2K}{b}.
\end{equation}
Indeed \(b^{-j}\le(2/b)2^{-j}\) for \(j\ge1\).
For all sufficiently large \(b\) we have therefore proved that
failure forces
\begin{equation}\label{tiny}
                0<\{b^{p-1}x\}<C_1/b<1
\end{equation}
with an absolute \(C_1\), where braces denote fractional part.

\subsection{What changes when we refine the grid?}\label{grid}

For the endpoint \(x=1/b^m\), any first failure would have \(n>m\)
by \eqref{gap}. Then \(b^{p-1}x\) is an integer, contradicting
\eqref{tiny}. For a target \(a/b^y\) the same argument rules out
a first failure after position \(y\). We only have to get that far.

\begin{proof}[Proof of \thm{exists}]
Write \(s=m+1\). Our targets are at most \(b^{-m}\), so the
first \(m\) terms are too large. We count in units of the grid
spacing \(b^{-y}\). At \(y=2s-1\) all repetitions of the chosen
terms come after \(y\). At \(y=2s\) just one row can contribute
a second time, namely row \(s\). That repetition accounts for
every missing value.

For later use, the excess of the full tail over its geometric
approximation satisfies, for \(j\ge1\),
\begin{equation*}
 L_j-b^{-j}=(b-1)\sum_{d>j}\frac{b^{-2d}}{1-b^{-d}}
   \le\frac{b^{-2j}}{(b+1)(1-b^{-j-1})}<b^{-2j-1}.
\end{equation*}

\emph{The complete grid.}
Take \(y=2s-1=2m+1\) and \(x=a/b^y\), \(1\le a\le b^s\).
Use the \(s\) base-\(b\) digits of \(a-1\), padded on the left
with zeros, as the multiplicities at \(s,\ldots,y\). With
geometric weights their sum is \((a-1)b^{-y}\), leaving one
grid spacing to spare. Replacing \(b^{-d}\) by \(w_d\) costs
at most \(L_m-b^{-m}<b^{-y}\).

Thus the remainder at \(y\) is positive and at most \(b^{-y}<L_y\).
This also ensures feasibility at each earlier step, since adding
back the copies chosen at a position increases the remainder by
at most the increase in the available tail. By \eqref{gap} these
are the forced greedy choices. At the endpoint \(a=b^s\) the
entire block of \(s\) digits consists of \(b-1\)'s.

\emph{The finer grid.}
Now take \(y=2s\). Write an integer \(0\le A<b^{s+1}\)
in \(s+1\) base-\(b\) digits \(a_s,\ldots,a_{2s}\), with leading
digit \(i=\lfloor A/b^s\rfloor\). The first repetition of row \(s\)
adds exactly \(i\) units. All later repetitions together add less
than one. In fact
\[
 b^{2s}\sum_{d=s}^{2s}a_dw_d=A+i+E,\qquad
 0\le E\le\frac{b-1}{b^s-1}+b^{2s}(L_s-b^{-s})
         <\frac1{b+1}+\frac1b<1 .
\]
Here the first bound on the right counts row \(s\) from its
third occurrence onwards, and the other rows start repeating
at \(2s+2\) or later. Thus this prefix works for the numerator
\(A+i+1\), again leaving a remainder in \((0,b^{-y}]\).

As \(A\) increases from zero, the numerators start at one and
increase by one except when the leading digit rises from \(k-1\)
to \(k\). There they skip \(k(b^s+1)\). The list goes beyond
\(b^{s+1}\), so this covers every required numerator except
these \(b-1\) values.

To see why the skipped values really are impossible, put
\(z=b^{-s}+b^{-2s}\). At \(x=kz\) we cannot take \(k\) copies
of \(w_s\), since \(w_s>z\). But
\[
 b^{2s}\big((k-1)w_s+L_s\big)
   =(k-1)(b^s+1)+b^s+\frac{k-1}{b^s-1}+b^{2s}(L_s-b^{-s})
   < k(b^s+1).
\]
Even \(k-1\) copies and the entire tail are insufficient.

For every prefix that works, a later first failure would give
\(p-1\ge n>y\) in \eqref{tiny}, contradicting \(b^y x\in\Z\).
The remainders therefore tend to zero. Uniqueness follows from
\eqref{gap}. All targets are strictly between zero and one with
reduced denominator dividing a power of \(b\), whereas every
finite sum has denominator coprime to \(b\).
\end{proof}

\subsection{Other targets}\label{other}

The strict lower bound in \eqref{tiny} allows the fractional part
to vanish as often as we wish in the next criterion.

\begin{corollary}\label{targets}
For all sufficiently large \(b\), a real number \(0<x\le1/b\) has
a representation with at most \(b-1\) copies per term if every
positive fractional part \(\{b^j x\}\), \(j\ge2\), is at least
\(C_1/b\). The representation may be finite.
\end{corollary}
\begin{proof}
A first failure would contradict \eqref{tiny}.
\end{proof}

When \(b\) is a power of two we can also start with \emph{any}
positive rational and halve it repeatedly. A whole arithmetic
progression of sufficiently late halvings works. The argument
applies to other perfect powers as well.

\begin{corollary}\label{powers}
Let \(b=g^k\) be sufficiently large, with integers \(g,k\ge2\).
For every rational \(x>0\) there is a residue class of \(M\) modulo
a positive integer such that for every sufficiently large \(M\) in
that class, \(x/g^M\) has a unique infinite representation as in
\thm{exists}. The cutoff on \(b\) is absolute.
\end{corollary}
\begin{proof}
The fractional parts of \(g^j x\) are eventually periodic with
some period \(D\). If they are eventually zero, use \(D=1\).
Otherwise some phase in their eventual cycle is at least \(1/g\),
since a smaller positive fraction is multiplied by \(g\) without
reduction. Choose \(-M\bmod D\) to be the index of such a phase.

For large \(M\), the target \(x/g^M\) is at most \(1/b\).
At a first failure \(n\), \eqref{failure} gives
\(kn-M>-\log_g x\), so \(n\to\infty\) as \(M\to\infty\).
Use the extra conditions of \lem{prime}. Then
\(k(p-1)-M\to\infty\) and this exponent is congruent to \(-M\)
modulo \(D\). The fractional part in \eqref{tiny} is either zero
or at least \(1/g\ge1/\sqrt b>C_1/b\), a contradiction.
For large \(M\) the reduced denominator has a prime factor of \(g\),
so the representation must be infinite.
\end{proof}

\section{Isolating one multiplicity}\label{isolate}

For the lower bound we do not know the rational target. We use
its eventual period to eliminate it. Put
\[
          F(n)=\sum_{d\mid n}a_d,\qquad
          T(y)=\sum_{j\ge1} b^{-j}F(y+j)\quad(y=0,1,\ldots).
\]
Expanding \eqref{sum} gives \(S=T(0)\). The identities
\begin{equation}\label{carry}
       F(n)+T(n)=bT(n-1),\qquad T(y)\equiv b^yS\pmod 1
\end{equation}
follow by shifting one place at a time. This is the divisor expansion
used by Erd\H{o}s \cite[pp.~63--64]{E48}.

For the rest of this section and \sect{lower}, suppose \(S\) is rational, with
\(0\le a_n\le b\) and infinitely many \(a_n>0\).
Replace the prescribed \(D\) of \thm{cost} by a multiple if necessary
so that it is a period of the fractional parts in \eqref{carry}
after a finite initial segment.

\subsection{Four places}

For distinct primes \(h,p\) the divisors of \(hp^2\) that do not
divide \(hp\) are \(p^2\) and \(hp^2\). The same subtraction without
\(h\) leaves only \(p^2\). Thus
\[
          F(hp^2)-F(hp)-F(p^2)+F(p)=a_{hp^2}.
\]
Apply the same subtraction to the tails, writing
\begin{equation}\label{delta}
           \Delta=T(hp^2)-T(hp)-T(p^2)+T(p).
\end{equation}
If \(p\equiv1\pmod D\) and \(p\) is sufficiently large, then
\(T(hp^2-1)-T(hp-1)\) and \(T(p^2-1)-T(p-1)\) are integers.
The first equality in \eqref{carry} now gives
\begin{equation}\label{cong}
                        a_{hp^2}+\Delta\in b\Z .
\end{equation}

In particular \(\Delta\) is an integer. If we can arrange
\(1\le\Delta\le C<b\), the only possible digit is \(b-\Delta\).
If \(-C\le\Delta\le-1\), the digit is \(-\Delta\).
Both residues are nonzero, so allowing \(b\) copies creates no
ambiguity. Our task is to force these two signs.

The main contribution at a place \(\ell\) comes from its successor.
For each of the four places write
\begin{equation}\label{remainder}
    bT(\ell)=F(\ell+1)+E(\ell),\qquad
    0\le E(\ell)\le 4\sum_{j\ge2}2^{-j}\tau(\ell+j).
\end{equation}
Indeed \(b^{1-j}F(\ell+j)\le b^{2-j}\tau(\ell+j)\).
We shall keep all four errors bounded, then make one of
the counts \(F(hp^2+1)\), \(F(hp+1)\) larger than its competitors.
The first has positive sign in \eqref{delta} and the second has
negative sign. An advantage of \eqref{cong} is that we only need to
get the sign right. Once \(b\Delta>0\), integrality gives
\(\Delta\ge1\).

\subsection{The prime estimate we will use}\label{sample}

For a positive integer \(u\), let \(\Omega(u)\) count prime factors
with multiplicity, and let \(\pr(u)\) be the least prime factor,
with \(\Omega(1)=0\) and \(\pr(1)=\infty\).
Write \(q^e\parallel u\) when \(q^e\mid u\) but \(q^{e+1}\nmid u\), for \(q\) prime. The next lemma controls
the factors left over after we specify a residue class. We state it
also for a single place to obtain \lem{prime} from the same proof.
All implied constants are absolute unless a dependence is indicated.

\begin{lemma}\label{sampling}
Take either the single polynomial \(P(t)=t\) or the four polynomials
\begin{equation}\label{rows}
                    t,\quad t^2,\quad ht,\quad ht^2
\end{equation}
with \(h>100\) a fixed prime. Let \(W\) be divisible by all primes
through 100 and, in the second case, by \(h\). Fix \(r\) coprime to \(W\) and put
\[
               g_{P,j}=\gcd(P(r)+j,W).
\]
Suppose that for each \(q^e\parallel W\) we have \(q^e\nmid g_{P,1}\),
and that for some \(A\ge1\),
\begin{equation}\label{gcond}
                g_{P,j}\le A(j+1)^A\qquad(j\ge2)
\end{equation}
for each \(P\). There are absolute constants \(\rho,C'>0\), \(R\in\N\)
and a constant \(K_A\) depending only on \(A\) with the following
property. For all sufficiently large \(X\) there are at least
\(X\exp(-C'(\log\log X)^2)\) primes \(X<p<2X\),
\(p\equiv r\pmod W\), for which, simultaneously for all the indicated \(P\),
\begin{align}
       P(p)+1&=g_{P,1}u_P,\qquad
         (u_P,W)=1,\quad \pr(u_P)>X^\rho,\quad\Omega(u_P)\le R,
                                                        \label{rough}\\
       \sum_{j\ge2}2^{-j}\tau(P(p)+j)&\le K_A .          \label{rest}
\end{align}
The starting point for \(X\) may depend on all the fixed data.
\end{lemma}

We defer the sieve to \sect{sieveapp}. Notice that no bound on
\(g_{P,1}\) is needed. We will put a large product of our choosing
there. For all other positions the same \(A\) must work however
many primes we put into that product.

\begin{proof}[Deduction of \lem{prime} from \lem{sampling}]
Use just \(t\), take \(W\) divisible by \(4D\) and by all primes
through 100, and use \(r=1\). Then \(g_{P,1}=2\) and
\(g_{P,j}\mid j+1\). The first term of \eqref{light} is at most
\(2^R\) by \eqref{rough}, since \(\tau(u)\le2^{\Omega(u)}\).
With \(X=n\), the bound exceeds \(\sqrt n+1\) for large \(n\). For \(D=1\) we cover the finitely many remaining
\(n\ge2\) by Bertrand's postulate \cite{Bertrand}, increasing the absolute constant
in \eqref{light}. Each individual series is finite since
\(\tau(p+j)\le p+j\).
\end{proof}

\section{Forcing either sign}\label{lower}

\subsection{How to make a large divisor count}

We need a supply of selected exponents that can be made to divide
one integer. We use the following part of \cite[Theorem~2]{Large}.
There are absolute positive integers \(A_0,R_0\) such that for
some \(c_0\le A_0\) there are \(v>1\) with
\[
             a_{c_0v}>0,\qquad \Omega(v)\le R_0,\qquad
                       \pr(v)\ \text{arbitrarily large}.
\]
In that theorem one can even take a product of a fixed number of
distinct primes. Here the bound on their number suffices.
This is the only result from \cite{Large} needed for the proof.

One might simply take many such \(v\)'s and make \(hp^2+1\)
divisible by all the \(c_0v\)'s. But a single competing divisor
could contribute \(b\) copies. Using a number of \(v\)'s that
grows with \(b\) would lose our upper bound for \(\Delta\). We
compare all contributions with the largest multiplicity that
recurs on the relevant products. This adapts the choice in
\cite[Lemma~7]{Large} and the insertion of disjoint products in
\cite[Lemma~4 and \S4]{Layers}.

Let \(L\) be the least common multiple of \(1,\ldots,\max(2,A_0)\),
and \(R_*=\max(R,R_0)\) with \(R\) from \lem{sampling}.
Take \(M\) maximal such that for some \(c\mid L\),
\begin{equation}\label{attain}
       a_{cv}=M,\qquad v>1,\qquad\Omega(v)\le R_*,
                         \qquad \pr(v)\ \text{arbitrarily large}.
\end{equation}
Fix a corresponding \(c\). We have \(M\ge1\). Moreover, above
one cutoff on \(\pr(v)\),
\begin{equation}\label{max}
       a_{dv}\le M\qquad
           (d\mid L,\ v>1,\ \Omega(v)\le R_*).
\end{equation}
Indeed there are only finitely many choices of \(d\) and of a
larger multiplicity. Including 2 in \(L\) allows for the
unavoidable factor 2 in each of our four successors.

\subsection{Two products, one prime in common}\label{products}

Let \(s\) be a positive integer, to be chosen independently of
\(b\). Choose \(2s\) instances of \eqref{attain}, with pairwise
coprime \(v\)'s all of whose prime factors exceed \(100+L+D\).
This is possible by raising the cutoff after each choice. Form
two products \(V_1,V_2\) of \(s\) such \(v\)'s each. Write \(c'=\lcm(2,c)\), so \(c'\mid L\).

We will force a small positive digit by raising the count at
\(hp+1\), and a nearly maximal digit by raising it at \(hp^2+1\).
We keep \(h\) fixed and choose \(p\) separately for each row. The required parts of the successors supported on
the primes of \(W\) in \lem{sampling} are
\begin{equation}\label{table}
\begin{array}{c|cccc}
          &p+1&p^2+1&hp+1&hp^2+1\\ \hline
  i=1     &2&2&c'V_1&c'\\
  i=2     &2&2&c'&c'V_2
\end{array}
\end{equation}
In row \(i\) call \(hp^i+1\) the \emph{marked} successor.
The contributions from divisors of 2 cancel in the first pair
of counts, and those from divisors of \(c'\) cancel in the second.
The marked successor alone has the extra factor \(V_i\).

\begin{lemma}\label{arrange}
There is a reduced residue class such that for every sufficiently
large prime \(h\) in it, each row of \eqref{table} can be imposed
by a unit class \(p\bmod W\) with
\(p\equiv1\pmod D\). The hypotheses of \lem{sampling} hold with
one absolute \(A\), independent of \(s,V_1,V_2,D,h\).
\end{lemma}

\begin{proof}
Start with all primes through 100 and all prime factors of \(LD\).
At each such prime \(q\) use exponent \(e\) large enough that
\(q^e\) contains the \(q\)-part of \(D\) and \(q^e>2L\).
Impose \(p\equiv1\pmod{q^e}\) in both rows. Require
\(h\equiv c-1\pmod{q^e}\) when \(q\mid c\), and
\(h\equiv1\pmod{q^e}\) otherwise. These are units. The prescribed
parts of the successors \(p^u+1\) are now exactly 2.
For \(hp^u+1\) we get \(c'\), since the primes of \(c\) supply
exactly \(c\), with an additional 2 if \(c\) is odd.

At \(q^a\parallel V_k\) use modulus \(q^{a+1}\). We need to put
a factor into \(hp^k+1\) without forcing any such factor into a
later offset of the other polynomial. For example, taking \(p\)
congruent to 2 when \(k=1\) would also force \(q^a\mid hp^2+2\).
Choose \(z=2/3\) instead. Neither \(z\) nor \(1/z\) is an integer.
With fractions interpreted by modular inversion impose
\begin{equation}\label{lifts}
       hz^k\equiv q^a-1,\qquad
       p\equiv
       \begin{cases}z&i=k,\\1&i\ne k\end{cases}
                       \pmod {q^{a+1}} .
\end{equation}
By the Chinese remainder theorem the conditions on \(h\) define
one reduced class modulo the product \(W_0\) of the prime powers
used so far, common to both rows. It contains infinitely many
primes by Dirichlet's theorem \cite[Theorem~4.2]{Petrow}.
Take \emph{any} prime \(h\) in it larger than all prime factors of
\(W_0\). Add \(p\equiv1\pmod h\) in both rows and put \(W=hW_0\).

In row \(i\), each \(q^a\parallel V_i\) divides the marked
successor exactly to exponent \(a\) by \eqref{lifts}.
For \(p^u+1\), \(u=1,2\), the numerators to test modulo \(q\)
are those of \(1+z^u\). For \(hp^u+1\) with \(u\ne i\), use
\(1-z^{u-i}\). At primes of the other product \(V_k\) the
tests use 2 and \(1-z^{-k}\).
All the nonzero numerators here have absolute value below 100.
The prime \(h\) divides none of the successors. This proves
\eqref{table}, including exactness of every prescribed valuation.

For \(j\ge2\), the starting primes together contribute to the
gcd a divisor of \((j+1)(j+c-1)\), and \(h\) contributes a divisor
of \(j(j+1)\). At \(q^a\parallel V_k\) reduce first modulo \(q^a\).
The possible residues of \(P(p)+j\) are
\[
\begin{array}{c|cc}
 &P(p)=p^u & P(p)=hp^u\\ \hline
 i=k & j+z^u & j-z^{u-k}\\
 i\ne k & j+1 & j-z^{-k}.
\end{array}
\]
In any one entry the numerator is nonzero and of size \(O(j+1)\).
It is the same for every prime of \(V_k\). Hence the product of the
gcd factors through exponents \(a\) divides that numerator.
Allowing the extra exponent at every prime costs at most its
square in total, since \(a+1\le2a\). There are just two products,
and \(c\le L\) is absolutely bounded. This proves \eqref{gcond}.
\end{proof}

\subsection{The size of the difference}

\begin{proof}[Proof of \thm{cost}]
Apply \lem{sampling} to either row of \eqref{table}. At each
\(\ell=P(p)\), \eqref{rest} and \eqref{remainder} give
\(0\le E(\ell)\le 4K_A\). Subtract \(F(2)\) at \(p+1,p^2+1\)
and \(F(c')\) at \(hp+1,hp^2+1\). This does not change the signed
combination. At an unmarked successor \(du_P\), where \(d=2\)
or \(c'\), we get for large \(X\)
\[
            0\le F(du_P)-F(d)
              =\sum_{e\mid d}\ \sum_{\substack{v\mid u_P\\v>1}}a_{ev}
              \le \tau(L)2^R M .
\]
The bound follows from \eqref{max} and \eqref{rough}. At the
marked successor the \(s\) distinct exponents \(cv\) used in
\(V_i\) alone contribute \(sM\) beyond \(F(c')\). The full
count there is at most \(b\tau(L)2^{sR_*+R}\).

In \eqref{delta} the marked sign is \((-1)^i\). One unmarked
count has the same sign, so the upper bound must allow for both.
Each is at most \(b\tau(L)2^{sR_*+R}\). Thus
\[
   \big(s-3\tau(L)2^R\big)M-16K_A
       \ \le\ (-1)^i b\Delta\
       \le\ 2b\tau(L)2^{sR_*+R}+16K_A .
\]
Choose \(s>3\tau(L)2^R+16K_A\). By \lem{arrange} the constant
\(A\) is independent of \(s\). We can thus fix \(s\) before choosing
the products. These determine the class of \(h\). Fix any sufficiently
large prime \(h\) in that class and let \(X\) grow.

Since \(M\ge1\) and \(\Delta\) is integral, \(1\le(-1)^i\Delta\le C\)
for an absolute \(C\). For \(b>C\), \eqref{cong} gives the required
digit at every prime in the corresponding sample. Take the larger
of the two starting thresholds for \(X\) in \lem{sampling}.
This gives both counts for the same \(h\) on every subsequent
interval. The first range forces the lower bound on \(m(b)\),
and \thm{exists} gives the upper bound.
\end{proof}

\section{Finding the primes}\label{sieveapp}

We prove \lem{sampling}. The problem is to find primes \(p\)
on which the successors \(P(p)+1\) have few prime factors left
after removing their fixed parts, while the divisor counts at later
offsets remain small on average. We can spend more effort on the
first few offsets because the weight in \eqref{rest} halves at each
step.

We use the decreasing cutoffs of \cite[Lemma~5]{Variation} and
\cite[Appendix~A]{Large}. Compare also \cite[Lemma~3]{Layers}.
There are two changes. Our variable must be prime, and two of our
polynomials have degree two. We count primes to show that enough
survive. For upper bounds on exceptional behavior among the
survivors we can count integers instead.

\subsection{The prime input}\label{bv}

Write \(\pi_X(q,a)\) for the number of primes in \((X,2X)\)
congruent to \(a\bmod q\), and \(\pi_X\) for their total number.
We use the following form of the Bombieri--Vinogradov estimate,
with a possible exceptional prime removed. For some absolute
\(\gamma>0\) and each sufficiently large \(X\) there is a set
\(\mathcal E_X\) of at most one prime, eventually disjoint from
any given finite set, such that
\begin{equation}\label{bvinput}
 \sum_{\substack{q\le X^{1/3}\\ l\nmid q\ (l\in\mathcal E_X)}}
    \max_{(a,q)=1}\left|\pi_X(q,a)-\frac{\pi_X}{\varphi(q)}\right|
          \ll X\exp(-\gamma\sqrt{\log X}).
\end{equation}
Here \(\varphi\) is Euler's totient function. See Maynard
\cite[Hypothesis~1(2) and proof of Theorem~3.2, p.~1526]{Maynard},
in particular the error estimate immediately after (6.15).
There \(B=1\) or \(B\) is a prime tending to infinity, which
we omit in the latter case. Take any one of the forms \(n+h_i\)
there with the number of forms fixed. Moving the endpoints by
\(O(1)\) costs \(O(X^{1/3})\) in the sum. We use the stated
exponential error because the proportion we retain can be smaller
than every fixed inverse power of \(\log X\).

\subsection{The restrictions and their cost}

Take \(J=\lceil B\log\log X\rceil\), where \(B\ge1\) is a large
absolute constant fixed at the end of the proof. Set
\[
        \rho_j=2^{-32}(j+1)^{-3},\qquad Z_j=X^{\rho_j}.
\]
Sift the primes \(p\equiv r\pmod W\), \(X<p<2X\).
For each prime \(q\nmid W\), \(q\notin\mathcal E_X\), forbid
all unit classes \(t\bmod q\) satisfying
\[
       P(t)+j\equiv0\pmod q
       \quad\text{for some }P,\quad
       1\le j\le J,\quad 100j<q\le Z_j.
\]
A single offset costs at most six classes, by the sum of the
degrees in \eqref{rows}. Write \(\nu_q\) for the number of
distinct forbidden classes, taking it to be zero at omitted primes.
In particular \(\nu_q\le6q/100\). The survival probability for
independent uniform unit residues is
\[
                      V=\prod_{q\nmid W}\left(1-\frac{\nu_q}{q-1}\right).
\]
We show that the number \(S_X\) of surviving primes satisfies
\begin{equation}\label{mass}
              S_X\gg \frac{VX}{\varphi(W)\log X},
          \qquad V\ge\exp(-O(J^2)).
\end{equation}
All constants in the sieve bounds are independent of \(W,r,h\)
once \(X\) is sufficiently large in terms of these parameters.

Group the primes outside \(W\) into bands
\(Z_{i+1}<q\le Z_i\) for \(1\le i<J\), and \(q\le Z_J\) for
the last band. In band \(i\) there are at most \(6i\) forbidden
unit classes at each prime. We shall also need the integer model
in which the forbidden classes include zero and residues are uniform
among \emph{all} classes. In both models the loss probability
\(\delta_q\) at \(q\) is at most \(7i/q\) and less than \(1/2\),
as \(q>100\). Write \(\mu_i=\sum\delta_q\) and
\(V_i=\prod(1-\delta_q)\) within that band. By Mertens' estimates
\cite[Theorem~2.15]{Petrow},
\[
 \mu_i\le100i\ (i<J),\qquad \mu_J\le100J^2,\qquad
 V_i\ge e^{-2\mu_i}.
\]
Indeed for \(i<J\) the reciprocal prime sum in the band is at most
\((\log Z_i+O(1))/\log Z_{i+1}<5\) by the estimate for
\(\sum_{q\le Z_i}(\log q)/q\). Even \(Z_J\) tends to infinity.
In the last band use \(\log\log X+O(1)\). This proves the estimate on \(V\).

To see why the band sizes matter, truncate inclusion--exclusion
in each band at the even order
\[
       k_i=10^4(i+1)\quad(i<J),\qquad k_J=10^4(J+1)^2 .
\]
If \(U_i\) is the resulting upper sum, \(G_i\) its last term and
\(I_i\) the indicator of surviving that band, the Bonferroni
inequalities give \(0\le U_i-I_i\le G_i\).
In either independent model
\[
       \E G_i\le\frac{\mu_i^{k_i}}{k_i!}
                  \le(e\mu_i/k_i)^{k_i}
                  \le 2^{-i-6}V_i .
\]
Thus
\begin{equation}\label{bonf}
 \prod_i U_i-\sum_i G_i\prod_{s\ne i}U_s
              \ \le\ \prod_i I_i\ \le\ \prod_i U_i .
\end{equation}
The left inequality follows by telescoping, using \(0\le I_i\le U_i\).
Independence between bands puts the expected values of both
bounding expressions between \(0.9\prod_i V_i\) and \(2\prod_i V_i\).
These estimates still hold if any set of restrictions is dropped,
using the new \(V_i\)'s.

Each term of the expanded bounds uses a squarefree modulus
\(d\le X^{1/32}\), since
\[
   \sum_{i=1}^J k_i\rho_i
       \le\frac{10^4}{2^{32}}\left(
             \sum_{i\ge1}\frac1{(i+1)^2}+\frac1{J+1}\right)<\frac1{32}.
\]
For each \(d\), the number of residue terms counted with multiplicity
is at most
\((J+1)\prod_i(7i)^{k_i}=\exp(O(J^2\log(2J)))\).
For primes, use the unit model. The Chinese remainder theorem
puts each term in one unit class modulo \(Wd\), and \(Wd\le X^{1/3}\) for large \(X\).
Any exceptional prime is absent from \(d\) by construction and
eventually absent from the fixed \(W\).
The main term of the lower expression in \eqref{bonf} is therefore
at least \(0.9V\pi_X/\varphi(W)\). The total error by \eqref{bvinput}
is at most
\[
          X\exp\bigl(-\gamma\sqrt{\log X}+O(J^2\log(2J))\bigr).
\]
Since \(\pi_X\sim X/\log X\), this proves \eqref{mass}.

\subsection{A residue bound after sifting}\label{residue}

Choose \(p\) uniformly among the survivors. For any \(d\le X^{1/10}\)
and any one class \(a\bmod Wd\) reducing to \(r\bmod W\), we claim
\begin{equation}\label{class}
              \Prob(p\equiv a\bmod Wd)\ll 2^{\omega(d)}/d ,
\end{equation}
where \(\omega\) counts distinct prime factors. The freedom to
let \(d\) contain an exceptional prime will be useful.

For the numerator count \emph{integers} in this class. In addition
to the forbidden unit classes exclude zero at every \(q\le Z_1\)
outside \(W\), including any exceptional prime. Primes in our
sample avoid these zeros because \(p>X\). In the integer model
the survival product is
\[
 V\prod_{\substack{q\le Z_1\\q\nmid W}}(1-1/q)
                    \asymp \frac{VW}{\varphi(W)\log X}
\]
by Mertens' product estimate. Drop the conditions at primes of \(d\).
This increases the product by at most \(2^{\omega(d)}\).
The remaining moduli are coprime to \(Wd\), so elementary counting
in the upper bound of \eqref{bonf} gives at most
\[
       O\left(\frac{X}{Wd}\,\frac{2^{\omega(d)}VW}
                       {\varphi(W)\log X}
                +X^{1/32+o(1)}\right)
\]
integers. The second term counts a rounding error of at most one
per residue term. Dividing by \eqref{mass} proves \eqref{class},
since even after normalization the error is \(o(X^{-1/10})\).

At offset one every prime factor of
\(u_P=(P(p)+1)/g_{P,1}\) lies above \(Z_1\), apart from a possible
exceptional prime. Indeed the assumption on \(g_{P,1}\) makes
\(u_P\) coprime to \(W\). If the exceptional prime is at most
\(Z_1\), discard all \(p\) for which it divides any \(P(p)+1\).
At most six classes modulo this prime are lost, a proportion
\(o(1)\) by \eqref{class}. On what remains, \eqref{rough} holds
with \(\rho=\rho_1\) and \(R=\lceil3/\rho\rceil\), since
\(P(p)+1\le X^3\) for sufficiently large \(X\).
We can continue to use \eqref{class} with at most a factor two
change of constant.

\subsection{Divisors of the quadratic values}\label{quadratic}

To control the later terms fix \(2\le j\le X\) and write
\(g=g_{P,j}\), \(N=(P(p)+j)/g\le X^3\). We only have a
probability bound for divisors through \(X^{1/10}\). For a
quadratic value even the square root can be much larger.
Instead we use
\begin{equation}\label{short}
        \tau(N)\le 2^{30}
             \sum_{\substack{d\mid N\\d\le X^{1/10}}}\tau(d)^{61}.
\end{equation}
Remove all prime factors greater than \(X^{1/10}\), at most 30
counted with multiplicity. Group the others by merging any two
groups whose product is at most \(X^{1/10}\) until no merger
is possible. At most one remaining group has product at most
\(X^{1/20}\), so there are at most 61 groups. Submultiplicativity
of \(\tau\) bounds their combined contribution by the largest
group divisor count to the power 61. If there are no groups use
\(d=1\). This proves \eqref{short}.

For \(d\le X^{1/10}\), the condition \(d\mid N\), or equivalently
\(gd\mid P(p)+j\), requires at most
\[
                  4\cdot 2^{\omega(d)} h^{\ind_{h\mid d}}
\]
unit classes modulo \(Wd\) above the given class modulo \(W\).
Omit the factor involving \(h\) in the single-polynomial case.
To check this bound, consider one prime \(q\mid d\).
\begin{itemize}
\item If \(q\nmid W\), there are at most two roots modulo \(q\).
      Each unit root lifts uniquely, since \(q\) is odd and the
      derivative is a unit there.
\item If \(q\mid W\), the full \(q\)-power of \(W\) must divide \(g\),
      or there are no lifts. At an odd \(q\) not dividing the leading
      coefficient the lift from the prescribed class is again unique.
      At 2, a square congruence has at most four unit roots at any
      exponent. This follows by factoring the difference of two odd
      squares, since one of the two factors has valuation one.
\item At \(q=h\) for \(hp^u+j\), first divide by \(h\)
      when possible. This loses at most one power of \(h\) in the
      modulus, hence at most a factor \(h\) in the count.
\end{itemize}
It follows from \eqref{class} that
\begin{equation}\label{div}
                  \Prob(d\mid N)\ll
                       \frac{4^{\omega(d)}h^{\ind_{h\mid d}}}{d}
                     \qquad(d\le X^{1/10}).
\end{equation}

We sum \eqref{div} with the weights of \eqref{short}. For an
upper bound take the product over eligible primes of the sums
over all their powers. A prime \(q\ne h\) has factor
\[
                 1+4\sum_{a\ge1}(a+1)^{61}/q^a=1+O(1/q).
\]
The factor at \(h\) is bounded absolutely since
\(h\sum_{a\ge1}(a+1)^{61}/h^a=O(1)\).
Primes in \(W\) that can occur must divide \(g\), so together
they cost at most \(\tau(g)^{O(1)}\). The exceptional prime
costs at most an absolute constant.

For \(j\le J\), all other eligible primes satisfy \(q\le100j\) or
\(Z_j<q\le X^{1/10}\). The sum of \(1/q\) over these ranges is
\(O(\log(2j))\) by Mertens, since \(1/\rho_j\) grows polynomially
in \(j\). For \(J<j\le X\) use all primes through \(X^{1/10}\).
Including the factor \(\tau(g)\) to return to the original integer,
we have proved, for absolute \(C_2,C_3\),
\[
  \E\tau(P(p)+j)
       \ll \tau(g)^{C_2}
           \begin{cases}
             (j+1)^{C_3}&2\le j\le J,\\
             (1+\log X)^{C_3}&J<j\le X .
           \end{cases}
\]
By \eqref{gcond} the first factor is polynomial in \(j+1\) with
constants depending only on \(A\). Choose \(B\) in the definition
of \(J\) so large that \((1+\log X)^{C_3}\le 2^{J/2}\) for
large \(X\). For \(j>X\) the trivial bound \(O_h(X^2+j)\)
suffices after weighting by \(2^{-j}\).

The sum of the left sides of \eqref{rest} over all the polynomials
therefore has expectation bounded solely in terms of \(A\).
At least half the remaining primes have this sum at most twice
the bound. By \eqref{mass} the number left is at least
\(cX\exp(-C_4J^2)/(\varphi(W)\log X)\) for absolute \(c,C_4>0\).
Since \(B\) is absolute and
\(\log(\varphi(W)\log X)=o((\log\log X)^2)\) for fixed \(W\),
this is at least \(X\exp(-C'(\log\log X)^2)\) for an absolute
\(C'\) and all sufficiently large \(X\). This proves \lem{sampling}. \hfill\(\square\)

\section{The same digits in different bases}\label{formula}

Which entries of the table in \sect{background} change when we
increase \(b\)? We can decide this without knowing \(b\). The rule works on a long initial
segment, though no one base can use it forever.

Fix \(m\ge1\) and work with sequences indexed by \(n>m\).
Write
\[
         (Zu)_n=\sum_{\substack{d\mid n\\d>m}}u_d,\qquad
         (JH)_n=H_{n+1},\qquad V=Z^{-1}JZ .
\]
Thus to compute \(Vu\), take divisor sums, read them one position
later, and undo the divisor sums. Explicitly, by M\"obius inversion,
\begin{equation}\label{transform}
       (Vu)_n=\sum_{\substack{d\mid n\\d>m}}\mu(n/d)(Zu)_{d+1},
\end{equation}
where \(\mu\) is the M\"obius function. We use \(\ind\) for an
indicator.

\begin{theorem}\label{rule}
For each \(m\ge1\) there is a unique sequence \(u_n\in\{0,1\}\)
on \(n>m\) satisfying
\begin{equation}\label{sign}
      u_{m+1}=1,\qquad (Zu)_n>0,\qquad
                      u_n=\ind_{\{(Vu)_n>0\}}\quad(n>m).
\end{equation}
For every sufficiently large integer \(b\), uniformly for all \(m\ge1\),
the multiplicities in the expansion of \(1/b^m\) satisfy
\begin{equation}\label{affine}
     a_n=b u_n-(Vu)_n\qquad (m<n\le m+N_b),\qquad
     N_b=\left\lfloor b^{(\log\log b+\log\log\log b-2)/\log 3}\right\rfloor .
\end{equation}
For each fixed \(b\ge2\), using the formula on the right of
\eqref{affine} at \emph{all} \(n>m\) gives an absolutely convergent
signed expansion of \(1/b^m\) with coefficients unbounded below.
\end{theorem}

\subsection{Reading the rule backwards}\label{backward}

The condition \((Zu)_p>0\) forces \(u_p=1\) at every prime \(p>m\).
These fixed values allow us to use \eqref{sign}, although the formula
for \(u_n\) involves \(u_{n+1}\).
For instance, when \(m=1\) the primes \(2,3,5,7\) have bit one.
Then
\[
   (Vu)_4=(Zu)_5-(Zu)_3=0,\qquad
   (Vu)_6=(Zu)_7-(Zu)_4-(Zu)_3=-1 .
\]
Hence \(u_4=u_6=0\), and \((Vu)_5=(Zu)_6=2\).
This explains the successive multiplicities \(0,b-2,1\)
at positions \(4,5,6\).

In general,
\begin{equation}\label{next}
          (Vu)_n=u_{n+1}+B_n(u),
\end{equation}
where \(B_n\) depends only on indices at most \(\lfloor n/2\rfloor+1\).
Indeed the proper divisors of \(n+1\) and the indices \(d+1\)
from proper divisors \(d\) of \(n\) all satisfy this bound.

Suppose two candidate words first differ at \(n\). Then \(n>m+1\)
and \(n\ge3\). For \(n\le i\le 2n-3\) the values \(B_i\) agree,
so a disagreement at \(i\) forces another at \(i+1\) by
\eqref{sign}. Yet there is a prime in \([n,2n-2]\) by Bertrand's
postulate applied at \(n-1\). Both bits there are one.
This proves uniqueness. It also shows how to compute the word
once existence is known. At the next undecided \(n>m+1\), set the
bit at the next prime \(p\ge n\) to one and work back from \(p-1\)
to \(n\), using only earlier known bits in the \(B_i\)'s.

\subsection{Why the carries give bits}

Use \thm{exists} at the endpoint \(1/b^m\) for sufficiently large
\(b\). Put \(F=Za\) on \(n>m\) and
\[
                H_n=\sum_{j\ge1} b^{-j}F(n-1+j).
\]
These numbers are positive integers. Indeed by \eqref{carry} their
fractional parts are those of \(b^{n-1}/b^m\), and there are
infinitely many later contributions. Also \(H_{m+1}=1\) since all
earlier multiplicities vanish. From \(Za=bH-JH\) we get
\begin{equation}\label{exact}
          u^{(b)}=Z^{-1}H,\qquad
          a_n=b u^{(b)}_n-(Vu^{(b)})_n .
\end{equation}
The two terms in the expression for \(a_n\) are integers. As long as
\(\lvert(Vu^{(b)})_n\rvert<b\), the only way to keep \(a_n\)
in \([0,b-1]\) is to take \(u^{(b)}_n=1\) when
\((Vu^{(b)})_n>0\) and \(u^{(b)}_n=0\) otherwise.
This gives \eqref{sign} on any initial segment with that bound.

\subsection{How far the rule holds}\label{range}

First suppose \(m\le N_b\). By \eqref{next} we need the bits
through \(m+N_b+1\).
The comparison in \sect{backward} may use a prime almost twice
as large as the first disagreement. Thus it suffices to prove
\[
       |(Vu^{(b)})_n|<b \qquad (m<n\le 2(m+N_b)+2).
\]

Here \(n\le 4N_b+2\). We keep the second term in our estimate
to get the extra \(\log\log\log b\) in \eqref{affine}.
Write \(\alpha=\log 3\), \(\beta=\log 2\).
For large \(N\) put \(Y=\log N\),
\(\delta=\beta/\log Y\) and \(\xi=\alpha/\log Y\).
We will take \(N=2N_b\). We first bound the divisor counts in
\(H\), then the sum over divisors in the inversion.

The prime number theorem gives
\[
        S(Y):=\sum_{q\le Y,\ q\ \mathrm{prime}}\log(Y/q)
          =\int_2^Y\frac{\pi(t)}t\,dt\sim\frac{Y}{\log Y}.
\]
Here \(\pi(t)\) counts the primes through \(t\).
We claim that for \(t\le5N\),
\[
          \tau(t)\le D_N t^\delta,\qquad
          \log D_N\le(\beta+o(1))\frac{Y}{(\log Y)^2}.
\]
Indeed primes \(q\le Y^{2/3}\) cost at most
\(O(Y^{2/3}\log Y)\) in \(\log D_N\), since their exponents are
\(O(Y)\). For \(q>Y^{2/3}\) we have \(q^\delta>2^{2/3}>3/2\),
so \((a+1)q^{-a\delta}\) decreases for integers \(a\ge1\).
Its maximum for \(a\ge0\) is therefore \(\max(1,2q^{-\delta})\).
The logarithms of these maxima sum to at most \(\delta S(Y)\),
as claimed.

For \(m<d\le 2N+2\) it follows that \(H_{d+1}\ll D_N d^\delta\).
Indeed \(F(d+j)\le(b-1)\tau(d+j)\), \(d+j\le d(1+j)\) and
\(\sum_{j\ge1}(b-1)b^{-j}(1+j)\le3\).
For \(d+j>5N\) the trivial bound \(\tau(d+j)\le d+j\)
suffices in the exponentially small remaining tail.

In the inversion it pays to keep the absolute value of the
M\"obius function. Only squarefree complementary divisors contribute.
For \(m<n\le2N+2\),
\[
  |(Vu^{(b)})_n|\ll D_N\sum_{d\mid n}|\mu(n/d)|d^\delta
              =D_N n^\delta\prod_{q\mid n,\ q\ \mathrm{prime}}
                                      (1+q^{-\delta}).
\]
After dividing by \(n^\xi\), each prime power \(q^a\parallel n\)
contributes \(q^{a(\delta-\xi)}(1+q^{-\delta})
\le (1+q^\delta)q^{-\xi}\).
For \(q\ge Y\) this is at most one by \(1+2^t\le3^t\) with
\(t=\log q/\log Y\ge1\). For \(q<Y\) it is at most
\(3q^{-\xi}=(Y/q)^\xi\). These smaller primes therefore add at
most \(\xi S(Y)\) to the logarithm. Together with the estimate on
\(D_N\) this gives
\begin{equation}\label{uniform}
 \log\big(1+|(Vu^{(b)})_n|\big)
 \le \frac{\alpha Y}{\log Y}
     +(\alpha+\beta+o(1))\frac{Y}{(\log Y)^2}.
\end{equation}

Set \(N=2N_b\) and \(\ell=\log\log b\). Then
\(\alpha Y=(\ell+\log\ell-2)\log b+O(1)\) and
\(\log Y=\ell+\log\ell-\log\alpha+o(1)\).
Dividing the right side of \eqref{uniform} by \(\log b\) gives
\[
           1+\frac{\log\alpha-1+\beta/\alpha+o(1)}{\ell}<1
\]
for large \(b\), since \(\log\alpha<1/10\) and
\(\beta/\alpha<2/3\). This proves the required strict bound
for \(m\le N_b\).

\paragraph{Passing to one word.}
For each fixed \(m\), eventually \(m\le N_b\), so we have
\eqref{sign} through
\(2(m+N_b)+2\) for \(u^{(b)}\). As \(b\to\infty\), choose a
subsequence on which every finite prefix stabilizes. All the
conditions in \eqref{sign} pass to the limit, since each uses
finitely many coordinates. This proves existence. The finite
comparison in \sect{backward} gives agreement with the unique
limiting word through \(m+N_b+1\) whenever \(m\le N_b\).
Equations \eqref{next} and \eqref{exact} give \eqref{affine}
through \(m+N_b\) in this case.

For \(m>N_b\) we can read the answer directly from the complete
grid in \sect{grid}. At \(1/b^m\) the first \(m+1\) digits after
\(m\) are all \(b-1\). And for \(m<j\le 2m+1\) the only divisor
of \(j\) above \(m\) is \(j\) itself. Hence \(u_j=(Zu)_j=1\)
by \eqref{sign}. For \(m<n\le m+N_b\) this gives
\((Vu)_n=u_{n+1}=1\), so \eqref{affine} gives exactly \(b-1\).
The base cutoff is therefore independent of \(m\).

\subsection{Why the rule cannot continue forever}

For the limiting word \(u\), put \(H=Zu\). The signed coefficients
\(c=bu-Vu\) grow at most polynomially by \eqref{transform},
so absolute convergence justifies
\[
    \sum_{n>m}\frac{c_n}{b^n-1}
       =\sum_{n>m}b^{-n}(bH_n-H_{n+1})
       =b^{-m}H_{m+1}=\frac1{b^m}.
\]
At a prime \(p>m\), however, \(c_p=b-H_{p+1}\).
Every prime divisor of \(p+1\) larger than \(m\) contributes one
to \(H_{p+1}\). By Dirichlet's theorem, \(p\) can be chosen
congruent to \(-1\) modulo a product of as many such primes as we
wish. Thus \(c_p\) is unbounded below. This completes the proof of
\thm{rule}. \hfill\(\square\)

For instance, the common formula for \(m=1\) gives \(a_{10}=2\)
and \(a_{17}=b-3\). Substituting \(b=2\) would already give
an excessive multiplicity at position 10 and a negative one at 17.
This illustrates a limitation of the formula. It says nothing
about failure of the actual binary greedy procedure.

\clearpage
\section*{Verification}
One AI reviewer checked the mathematics and exposition of both
the 14-page draft and the 15-page revision, proposed strengthenings
and independently reproduced the finite calculations. The reviewer
supplied the result in \hyperref[further]{Appendix~\ref*{further}}
during the second review. The proofs have not been formally verified.

Run \texttt{python3 -IB verify.py} in the accompanying \texttt{checks/}
directory. For \(2\le b\le10\) and \(1\le m\le4\), the program
checks every target on both grids of \sect{grid} through the
position given by its grid exponent. It checks the predicted
prefixes on \(249{,}564\) targets on the first grids and locates
all 180 omissions among \(2{,}227{,}584\) targets on the finer
grids. For \hyperref[blocks]{Proposition~\ref*{blocks}} it
enumerates \(4{,}041{,}456\) prefixes on ten further grids, confirming
the locations of all \(1{,}379\) omissions. It also checks block
endpoints on 162 grids. These tests concern finite prefixes only.

For every \(2\le n\le16{,}000\) the program finds
a prime \(n<p<2n\) for which
\[
          \frac1{b^2-1}+(b-1)\sum_{j\ge1}b^{-1-j}\tau(p+j)<1
                           \qquad(b\ge7).
\]
At \(b=7\) it sums the first 35 contributions and bounds the
rest using \(\tau(p+j)\le p+j\). For the same \(p\), each term
of the bound decreases with \(b\ge7\). This verifies the strict upper bound needed
in \eqref{read} on a finite range. It does not prove \thm{exists}
at base 7.

The program also checks the diagram, \(12{,}480\) local tests of
\eqref{lifts}, \(192\) instances of \eqref{table} and the four-place
cancellation on \(110\) ordered pairs of primes. It compares
\eqref{affine} against \(53{,}155\) greedy decisions certified by
integer bounds. These cover \(m=1,2,3,4,5,8,13,32,101\) at bases
\(97,128,211,257,512\) through position \(1{,}200\).
The proofs do not rely on these computations.

\clearpage
\appendix
\section{Locating the gaps on finer grids}\label{further}

In \sect{grid} the multiplicity at \(m+1\) shifts a whole block
of numerators. As we refine the grid, more terms contribute a second
time. Reading just their multiplicities locates every gap in the range below.

\begin{proposition}\label{blocks}
For every sufficiently large integer \(b\) and all integers \(m\ge1\),
\(2m+1\le y\le3m+1\), exactly
\[
                  (b-1)\sum_{d=m+1}^{\lfloor y/2\rfloor} b^{y-2d}
\]
positive multiples of \(1/b^y\) in \((0,1/b^m]\) cannot be made
with at most \(b-1\) copies of each \(w_n\). Every other such
multiple has a unique infinite representation.
\end{proposition}

Here are the locations. Set \(s=m+1\), \(r=\lfloor y/2\rfloor\)
and \(Q=b^{y-r}\). Write \(0\le H<b^{r-s+1}\) in \(r-s+1\)
base-\(b\) digits \(a_s,\ldots,a_r\), including leading zeros.
The representable numerators over \(b^y\) form the consecutive blocks
\[
         HQ+D(H)+1,\ \ldots,\ (H+1)Q+D(H),
           \qquad D(H)=\sum_{d=s}^r a_d b^{y-2d},
\]
stopping at \(b^{y-m}\). If \(r<s\), there is just one block with
\(H=D(H)=0\). At \(y=2s\) the shift is \(H\), giving the isolated
omissions in \thm{exists}. At \(y=2s+1\) for \(m\ge2\) the shift
is \(bH\), giving \(b-1\) runs of \(b\) consecutive omissions.

\begin{proof}
The first \(m\) digits vanish. Let \(A\) be the base-\(b\)
integer with digits \(a_s,\ldots,a_y\), so \(H=\lfloor A/Q\rfloor\).
In units of \(b^{-y}\), first occurrences through \(y\) contribute
\(A\) and second occurrences contribute \(D(H)\). No third
occurrence is that early.

We show that all repetitions strictly after \(y\) contribute less
than one unit even at full multiplicity. Let \(c_j\) count the
factorizations \(y+j=kd\) with \(k\ge2,\ d\ge s\).
Among the first four positions there is an empty one, say \(t\),
with \(c_j\le1\) for \(j<t\). Indeed, if \(y\le3s-3\) only doubles
are possible at \(y+1,y+2\), so take the odd position. At \(y=3s-2\)
with \(s\) even, \(3s-1\) is already empty. For \(s\) odd the four
counts are \(1,1,1,0\), since \(s\ge3\) and \(3s+2<4s\).

Counting possible \(k\)'s gives \(c_j\le3+j/2\). Summing before
and after the empty position gives, for \(b\ge7\),
\[
 (b-1)\sum_{j\ge1}c_j b^{-j}
 \le 1-b^{1-t}+b^{-t}\left(3+\frac t2+\frac{b}{2(b-1)}\right)
 \le 1-(b-6)b^{-t}<1 .
\]
Every nonempty selection has a repetition after \(y\), and first
occurrences after \(y\) add at most one unit. Thus the numerator
lies strictly between \(A+D(H)\) and \(A+D(H)+2\).
Conversely, at \(A+D(H)+1\) the prefix leaves a remainder in
\((0,b^{-y}]\). It is forced by \eqref{gap}, and \eqref{tiny} rules
out any later failure as in \sect{grid}. The same denominator
argument excludes a finite sum.

For fixed \(H\) the last \(y-r\) digits give the stated \(Q\)
consecutive numerators. The shifts increase strictly because
\(D(H)\) reads the digits of \(H\) in base \(b^2\), multiplied by
\(b^{y-2r}\). Their maximum is
\[
        D_{\max}=(b-1)\sum_{d=s}^{r} b^{y-2d}
                       < b^{y-2s+1}\le Q .
\]
The uncut blocks contain \(b^{y-m}\) integers altogether. The last
ends at \(b^{y-m}+D_{\max}\) and starts at or below \(b^{y-m}\).
Truncation therefore removes exactly \(D_{\max}\) entries, leaving
that many missing numerators in the grid.
\end{proof}
\end{document}